\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.78in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{xcolor}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\fsupp}{\operatorname{supp}_F}
\newcommand{\coeff}[1]{[F_{k+2,#1}]}
\begin{document}
\begin{center}
{\Large\bfseries Isolated feet and three-term comparison certificates\par}
\vspace{4pt}
{\small Addendum to \emph{F-positivity for two-foot posets}\par}
\vspace{10pt}
Robert Barritz\par
\vspace{3pt}
{\small Prepared with substantive AI assistance\par}
\vspace{6pt}
{\small Preprint \textperiodcentered{} Version 1 \textperiodcentered{} 3 December 2026\par}
\end{center}

\begin{abstract}
The two-foot comparison theorem extends to an isolated second foot with the
same endpoint inequalities. On the enlarged family, at most three
two-descent terms determined by the source decide a comparison within
either orientation. A failed same-orientation comparison has a source term
absent from the target. A common maximum gives the lower
classification, and two-descent coefficients are encoded by a product of interval sums.
Order duality gives the upper results.
\end{abstract}

\noindent\textbf{Assurance status.}
\textbf{All proved results in this paper are formalized and verified in Lean.}
A separate executor rebuilt all 37 project modules from source using
prepared, pinned dependency objects and replayed them with Lean's kernel
in a separate process. The author-side supplementary replay checked the
explicit upper witnesses and the enlarged two-descent formula.
No human mathematical examination is recorded.

\section{Introduction}

Version~2 of \emph{F-positivity for two-foot posets}~\cite{twofoot}
requires the second foot to be attached to the spine in its classification.
The earlier interval-feet preprint~\cite[Theorem~1]{window} proposes a
broader window-count criterion, with a provisional proof, for all-weak
interval-foot orders of common spine length and foot count. Its domain
includes the present family, with an isolated foot represented by
$[0,k+1]$. We verify the endpoint and support criteria and the comparison
certificates below in Lean. The broader window-count result is outside
the verification's scope.

The key to the classification is that adding a common maximum turns
the isolated lower input into the attached case at the new spine length.
For the certificate, two terms test the two-sided foot, and a third
forces the remaining inequalities when the target's lower foot attaches
earlier than the source's. Duality gives the upper cases.

\section{Including an isolated second foot}

In the notation of Version~2~\cite{twofoot}, the displayed spine is
$c_1<\cdots<c_k$. A two-sided foot $z$ satisfies $c_a<z<c_b$, where
$1\le a$ and $a+2\le b\le k$. The second foot $y$ satisfies
$y<c_j$ in the lower order $D_k(a,b,j)$ and $c_j<y$ in the upper order
$U_k(a,b,j)$. We allow $2\le j\le k+1$ for the lower family and
$0\le j\le k-1$ for the upper family. At the boundary values $k+1$
and $0$ the relation involving $y$ is omitted. Both descriptions then
give the same order $I_k(a,b)$. In each presentation the displayed spine
and foot relations generate the order. The omitted values $j=1$ (lower)
and $j=k$ (upper) would lengthen the displayed spine. The conditions
on $a,b$ imply $k\ge3$. All comparisons have a common spine length. For a naturally labeled
poset \(P\), define \(K_P=\sum_f\prod_{v\in P}x_{f(v)}\), where \(f\)
ranges over the weakly order-preserving maps from \(P\) to the positive
integers. Write \(P\le_F Q\) when \(K_Q-K_P\) has nonnegative
coefficients in the fundamental basis. We write $F_{m,S}$
for the degree-$m$ fundamental function indexed by a descent set $S$ and
$\fsupp(K_P)$ for the indexing sets with nonzero coefficient.

\begin{theorem}\label{thm:extension}
Within either enlarged family, $P\le_F Q$ is equivalent to
$\fsupp(K_P)\subseteq\fsupp(K_Q)$. For a source with parameters
$(a,b,j)$ and target with parameters $(A,B,J)$ the equivalent endpoint
conditions are
\begin{align}
\text{lower:}\quad&
 A\le a,\quad b\le B,\quad [j\le J\ \text{or}\ (b\le J\ \text{and}\ j\le B)],\label{eq:lower}\\
\text{upper:}\quad&
 A\le a,\quad b\le B,\quad [J\le j\ \text{or}\ (J\le a\ \text{and}\ A\le j)].\label{eq:upper}
\end{align}
Opposite orientations with genuinely attached second feet are incomparable
in support and in the $F$-order. If an input is isolated, it can be written
in the orientation of the other input, and the corresponding condition
\eqref{eq:lower} or \eqref{eq:upper} decides the comparison.
\end{theorem}

\begin{proof}
We use the following clauses of Version~2, Theorem~1~\cite{twofoot}.
At a common spine length \(m\), the attached lower range is \(2\le j\le m\)
and the attached upper range is \(1\le j\le m-1\), with the same
two-sided-foot bounds. In either orientation, fundamental support
inclusion and \(F\)-positivity are equivalent to the corresponding
endpoint test \eqref{eq:lower} or \eqref{eq:upper}. Attached inputs of
opposite orientations are incomparable in both orders.

\textit{The common maximum.} Append a common maximum $c_{k+1}$ to both lower orders. The result on
each side is the lower presentation at spine length $k+1$ with the same
parameters. In the isolated case, $y<c_{k+1}$ is exactly the relation
needed to place the old isolated foot below the new maximum. Give the
new maximum the largest label. Appending it to the linear extensions
gives a bijection that preserves every descent set, so both support
containment and coefficientwise comparison are preserved and reflected.
The enlarged lower inputs satisfy the attached bounds at \(m=k+1\).
The parent result supplies both the support--positivity equivalence
and \eqref{eq:lower}, which therefore hold at the original length.
Reverse each extension and complement
its labels to obtain an extension of the dual order. In degree $k+2$
this sends each descent position $r$ to $k+2-r$, permuting the
fundamental coefficients. Reindex the reversed spine by \(c_i\mapsto c_{k+1-i}\). The upper range
\(0\le j\le k-1\) becomes \(2\le k+1-j\le k+1\), the enlarged lower
range. Apply \eqref{eq:lower} to the dual parameters
\[
(a',b',j')=(k+1-b,k+1-a,k+1-j),\qquad
(A',B',J')=(k+1-B,k+1-A,k+1-J).
\]
The bounds \(A'\le a'\) and \(b'\le B'\) become \(b\le B\) and \(A\le a\).
The disjunction becomes \(J\le j\) or \((J\le a\ \text{and}\ A\le j)\),
giving \eqref{eq:upper}.
The mixed attached cases are already covered by Version~2.
\end{proof}

\begin{corollary}
For a lower or upper source \(P\) with two-sided interval \( [a,b] \),
\(P\le_F I_k(A,B)\) exactly when \(A\le a\) and \(b\le B\).
For an attached target \(Q\) in the enlarged family,
\(I_k(a,b)\not\le_F Q\).
\end{corollary}

\begin{proof}
Use the lower or upper description of the isolated order as appropriate.
At an isolated target the first disjunct holds automatically. At an
isolated source with an attached target the first disjunct fails. The
second disjunct would require $k+1\le B$ in the lower case or $A\le 0$
in the upper case, both impossible.
\end{proof}

\section{A certificate from three source terms}

\begin{theorem}\label{thm:witnesses}
For a lower source $P=D_k(a,b,j)$ with $2\le j\le k+1$, put
\[
 W_D(a,b,j)=\bigl\{\{1,a+2\},\ \{1,b\},\
               \{\min(b,j)-1,\max(b,j)\}\bigr\}.
\]
Repetitions are suppressed and every member is in $\fsupp(K_P)$.
For a lower target $Q$ in the enlarged domain,
\[
 P\le_F Q\quad\Longleftrightarrow\quad W_D(a,b,j)\subseteq\fsupp(K_Q).
\]
Consequently, a failed lower comparison has a witness $S\in W_D(a,b,j)$
with $\coeff{S}K_P>0$ and $\coeff{S}K_Q=0$.
For upper inputs use the lower witnesses of the dual source and
reflect each index $r$ to $k+2-r$. Thus for $U_k(a,b,j)$ put
\[
 W_U(a,b,j)=\bigl\{\{a+1,k+1\},\{b-1,k+1\},
                  \{\min(a,j)+1,\max(a,j)+2\}\bigr\}.
\]
The same support and missing-term criteria hold for two upper inputs.
For an isolated source use the witnesses for its chosen presentation.
\end{theorem}

\begin{proof}
For a naturally labeled \(n\)-element poset the Gessel--Stanley expansion is
\[
 K_P=\sum_{\pi\in L(P)}F_{n,\operatorname{Des}(\pi)},
\]
where \(L(P)\) is the set of linear extensions and \(r\in\operatorname{Des}(\pi)\)
when the label at position \(r\) exceeds the next label
\cite[equation~(5)]{twofoot}.

Label the source by increasing integers in the order
\(y,c_1,\ldots,c_a,z,c_{a+1},\ldots,c_k\). This is a natural labeling:
the label of \(z\) is greater than all its required predecessors' labels
and less than all its required successors' labels. Insert \(y\) after
\(s\) spine vertices and \(z\) after \(t\), where \(0\le s<j\) and
\(a\le t<b\). Both orders of the feet are allowed when \(s=t\).
If \(j\le a\), the forced relation \(y<z\) is accounted for by
\(s<j\le a\le t\).

\textit{The two-descent encoding.} A descent can only end at \(y\) or
\(z\). A spine vertex \(c_t\) immediately before \(z\) has a larger label
exactly when \(t>a\). In distinct gaps there are two descents exactly
when \(s\ge1\) and \(t>a\). In the same gap these inequalities again give two descents
if the order is \(z,y\), since a spine vertex then precedes \(z\) and
\(z\) precedes \(y\). The order \(y,z\) has at most one descent.
In all two-descent cases the descent set is
\(\{\min(s,t),\max(s,t)+1\}\).
Consequently the two-descent coefficients are encoded by the product
\[
 (u_1+\cdots+u_{j-1})(u_{a+1}+\cdots+u_{b-1})
\]
in commuting auxiliary variables. The first factor chooses the gap of
\(y\) and the second the gap of \(z\), so multiplicities count ordered
pairs \((s,t)\). The monomial \(u_hu_i\) gives
\(\{\min(h,i),\max(h,i)+1\}\). Conversely, \(\{p,q\}\) with \(p<q\)
determines the multiset of indices \(p,q-1\), also for squares.
This extends the product in Version~2~\cite[Lemma~2, equation~(7)]{twofoot}
directly to the isolated case.

The three witnesses come from \(u_1u_{a+1}\), \(u_1u_{b-1}\), and
\(u_{j-1}u_{b-1}\), which all occur in the source. In the target,
\(u_1\) can only come from the first factor since \(A\ge1\). The first
two tests therefore force \(A\le a\) and \(b\le B\). If \(j\le J\),
these already give the lower endpoint criterion.

\textit{The third witness when \(J<j\).} The target's first factor cannot supply \(u_{j-1}\), so the second factor must
supply it and \(j\le B\). The first factor must then supply \(u_{b-1}\),
giving \(b\le J\). For \(j=b\) the third monomial is a square and
requires one copy from each factor, so this reasoning still applies.
The tests imply positivity by Theorem~\ref{thm:extension}. Positivity
implies that every source term occurs in the target, proving the converse.
The upper statement
follows by reflecting the descent sets under the coefficient permutation
from Theorem~\ref{thm:extension}. The displayed upper sets are the
images of the lower sets with the substituted dual parameters.
\end{proof}

\section{Scope, further extensions, and assurance}

\subsection*{Scope and further directions}
The classification concerns one two-sided foot and one lower, upper,
or isolated foot, with a common spine length. The three-term test
applies within a single orientation. Comparisons with two two-sided
feet and the broader provisional window-count criterion of~\cite{window}
are outside the proved scope.

\subsection*{Research standard, status and verification}
This paper follows the author's \emph{AI Assisted Mathematical Research
Public Release Standard} (AIM-R), version~2.6, editorial edition~2~\cite{aimr}.
The classification and comparison certificates are established by
mechanical verification. The claim map links the statements to Lean,
including the separately compiled and replayed clause checks. The axiom
audit found only Lean's three standard axioms.

\subsection*{AI assistance and actual human assessment}
Claude supplied the common-maximum extension and its Lean proof, adapting
the parent duality argument. ChatGPT derived the three-term certificate and
supplied its initial Lean implementation. Codex integrated and verified the
formalization and drafted the addendum. Claude and ChatGPT reviewed earlier
editions, and ChatGPT rebuilt and checked the locked Lean project.
Robert Barritz directed the work and is responsible for release and
corrections. No human mathematical examination is recorded.

\subsection*{Tools and computational resources}
The formal checks used Lean~4.19.0 with pinned dependency builds.
Enumeration of linear extensions tested the endpoint, support and witness
criteria for \(87{,}804\) ordered same-orientation parameter comparisons
through spine length eight, including \(22{,}064\) with an isolated input.
The archive also provides a finite check covering \(175{,}608\) ordered
parameter comparisons across both orientations.

\subsection*{Reproducibility and supporting material}
{\raggedright
The archive \nolinkurl{Two_foot_addendum_V1_support.zip}, available with this paper at
\href{https://doi.org/10.5281/zenodo.24790363}{doi:10.5281/zenodo.24790363}, contains the
manuscript source, Lean sources and reproduction instructions.\par
See \texttt{VERIFICATION\_REPORT.md} in the ZIP for verification and
reproducibility.\par}

\subsection*{Reuse and declarations}
The author's original material is available under
\href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}.
Cited and third-party material retains its applicable terms.

\subsection*{Comments and Corrections}
Comments, questions and suggested corrections are welcome at
\url{https://tally.so/r/XxVr7O}. For a specific result, please include
the edition and statement or page. Released editions are preserved,
and substantive corrections are linked to the affected version.

\end{document}